\documentclass[11pt]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,mathtools}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\op}{\mathrm{op}}
\newcommand{\F}{\mathrm F}
\newcommand{\N}{\mathcal N}
\newcommand{\R}{\mathcal R}
\title{Sharp bounded-error certification of calibrated proportionality in symmetric positive pencils}
\author{Atsuo Sadahiro}
\date{8 December 2026 --- v1.0.0}
\begin{document}
\maketitle
\begin{abstract}
We study a fixed calibrated positive matrix pencil from common-input resolvent observations. For a fully visible static model, we prove a sharp dichotomy for the null-indistinguishability radius under bounded adversarial measurement error: the radius is of order $\eta$ when the input codimension is at most one and of order $\sqrt\eta$ otherwise. We identify the first-variation kernel and obtain sharp componentwise resolutions. For protocols restricted to a static and one dynamic slice, a positive-semidefinite closure of a symmetric realization orbit determines the limiting noisy radius. At input codimension one a reflection threshold separates stable certification from a nonvanishing ambiguity, even at a boundary where exact positive-definite identification is unique. Two distinct positive dynamic slices, with $2d$ full matrix observations per slice for block Krylov grade $d$, already attain the same sharp exponents when the static model is fixed and known; together with the single-slice obstruction this gives a sharp dynamic-slice count for stable null certification. Three fully visible equally spaced slices, including the static slice, determine the mismatch norm through spectral moments when the static model must be inferred from responses. We give conditional finite-error Gram and shared-source trace enclosures, with explicit failure gates. The wave interpretation is conditional; no microscopic derivation, priority claim, external expert review or formal verification is asserted.
\end{abstract}
\section{Model and information contract}
Let $K=K^T\succ0$, $Z\in\mathbb R^{n\times p}$ be nonzero, and $c>0$. An unknown symmetric $D\succ0$ has mismatch $C=D-cI$, $\delta=\|C\|_\F$. Observations are
\begin{equation}G_C(s,u)=Z^T(K+(u+cs)I+sC)^{-1}Z,\qquad s,u\ge0.\label{eq:response}\end{equation}
This is the mass-normalized form of a pencil $A+sB+uM$ with $A,M,B\succ0$, $K=M^{-1/2}AM^{-1/2}$, $D=M^{-1/2}BM^{-1/2}$, and $Z=M^{1/2}R$ for an input $MR$. The static response $g(t)=G_C(0,t)$ is independent of $C$. Let $W(t)=(K+tI)^{-1}Z$, $E=\operatorname{span}_{j\ge0}\operatorname{im}K^jZ$, $k=\rank Z$ and $m=n-k$. Full visibility means $E=\mathbb R^n$. The block Krylov grade $d$ is the smallest positive $j$ at which $E_j=\operatorname{span}_{0\le l<j}\operatorname{im}K^l Z$ equals $E_{j+1}$.

Two information models must be separated. Sections 2--4 treat the fixed static model $K,Z,c$ and its dimension $n$ as exact and known, including the null response at any specified node. Each matrix response has arbitrary additive Frobenius error at most $\eta$, without a stochastic assumption. Sections 5--6 use symmetric entrywise boxes for static and dynamic measurements, exact nodes and an independent dimension or rank cap. Their certificates require a consistent underlying positive model; they are sufficient enclosures, not general feasibility tests. Measurement boxes are not derived from the unknown physical truth by the certifier.

For a set $Q$ of query coordinates define the null-indistinguishability radius
\begin{equation}\R_Q(\eta)=\sup\{\|C\|_\F:D=cI+C\succ0,\ \sup_{q\in Q}\|G_C(q)-G_0(q)\|_\F\le2\eta\}.\label{eq:radius}\end{equation}
The factor two is the overlap condition for two measurement error balls. The pointwise midpoint is a common admissible transcript, also for adaptive queries with adversarial errors. This radius concerns sound certification relative to the specified proportional null, not estimation of arbitrary pairs of alternatives or stochastic minimax risk. It is a null-centered deterministic modulus of continuity in the spirit of optimal recovery \cite{donoho}; the general modulus/indistinguishability principle is not new.
\section{Calibrated rays and a global mismatch bound}
For $h>0$, $t\ge2ch$ put $Q_t=K+tI$, $Y=Q_t^{-1/2}Z$, $T=hQ_t^{-1/2}CQ_t^{-1/2}$, $G_j=G_C(jh,t-jch)$, and $G_0=g(t)$. Both $I+T$ and $I+2T$ are positive definite. The scalar rational identities applied by spectral calculus give
\begin{align}
 \Delta&=G_0-2G_1+G_2=Y^TF(T)Y,\quad F(T)=2T^2(I+T)^{-1}(I+2T)^{-1}\succeq0,\label{eq:gap}\\
 hW(t)^TCW(t)-D_h&=Y^TTF(T)Y,\quad D_h=(3G_0-4G_1+G_2)/2.\label{eq:slope}
\end{align}
In particular $\tr\Delta=0$ if and only if $CW(t)=0$. This inverse-convexity mechanism is standard in spirit; see \cite{nordstrom}. Its use here is for a specified calibrated property-testing protocol.
\begin{lemma}[Exact ray count, conditional on the fixed static model]\label{lem:grade}
For $j$ distinct positive bases $t_i$, the span of the columns of $W(t_i)$ has dimension $\dim E_j$. Thus $d$ bases suffice to certify $C|_E=0$ by zero gaps, and fewer than $d$ bases cannot do so uniformly in a deterministic fixed-calibration ray protocol, even with adaptive choices of bases and steps. This count does not include the cost of determining the static grade.
\end{lemma}
\begin{proof}Let $P(x)=\prod_i(x+t_i)$. The polynomials $P(x)/(x+t_i)$ form a basis of degree below $j$ by evaluation at $-t_i$, so the span is $P(K)^{-1}E_j$. When it is smaller than $E$, choose a nonzero $v\in E$ orthogonal to the span, and set $C=avv^T$ with $a>0$. Then $(Q_t+sC)^{-1}Z=W(t)$ on each queried matched line (since $(Q_t+sC)W(t)=Z$), and $D=cI+C\succ0$. On the exact null transcript, any deterministic adaptive algorithm stopping before $d$ distinct bases admits the same alternative after its choices are fixed. The alternative has nonzero restriction to $E$.\end{proof}
\begin{proposition}[Global full-visibility bound]\label{prop:global}
Take finitely many bases $t_i\ge2ch_i$ with $h_i>0$ and assume full visibility. Suppose $\ell I\preceq K\preceq bI$ and
\[
 \sum_i\frac{h_i^2}{b+t_i}W(t_i)W(t_i)^T\succeq\alpha_w I,\qquad \alpha_w>0.
\]
Put $a=\max_i h_i/(\ell+t_i)$, where $\ell\ge0$, and $Q=\sum_i\overline{\tr\Delta_i}/(2\alpha_w)$ for nonnegative verified trace-gap upper bounds. Then
\begin{equation}\delta^2\le Q(1+a\delta)(1+2a\delta).\label{eq:self}\end{equation}
If $2a^2Q<1$, the nonnegative root of $(1-2a^2Q)x^2-3aQx-Q=0$ is a verified upper bound; otherwise this procedure returns HOLD. No independent upper bound on $D$ is required.
\end{proposition}
\begin{proof}For each ray, $\|T\|_\op\le a\delta$ and the inverse product in \eqref{eq:gap} is bounded below by $[(1+a\delta)(1+2a\delta)]^{-1}I$. Moreover $\|TY\|_\F^2\ge h_i^2\|CW(t_i)\|_\F^2/(b+t_i)$. Sum the resulting trace inequalities and use the frame lower bound. The quadratic gate follows by rearrangement.\end{proof}
Negative trace-gap upper bounds are inconsistent with the assumed model and boxes. Partial visibility does not justify a bound on the full mismatch or leakage to the hidden complement.
\section{Sharp error exponents and the first-variation kernel}
\begin{theorem}[Derivative kernel]\label{thm:kernel}
Assume full visibility. On real symmetric $C$, consider the linear map $\mathcal D(C)(t)=W(t)^TCW(t)$ for $t>0$. Then
\begin{equation}\N=\ker\mathcal D=\{[K,\Omega]:\Omega^T=-\Omega,\ \Omega Z=0\},\qquad \dim\N=\binom{n-k}{2}.\label{eq:kernel}\end{equation}
If $K$ has $q$ distinct eigenvalues, $2q-1$ distinct positive nodes already determine the same kernel.
\end{theorem}
\begin{proof}Since $KW=Z-tW$, the inclusion from right to left follows from $\Omega Z=0$ and skew-symmetry. For the converse, orthogonally block-diagonalize $K$ with distinct eigenvalues $\lambda_j$. The block $Z_j$ on each eigenspace has full row rank by full visibility. The rational identity $\sum_{j,l}Z_j^TC_{jl}Z_l/[(t+\lambda_j)(t+\lambda_l)]=0$ gives $C_{jj}=0$ by the double-pole coefficients and the row rank. Put $\Omega_{jl}=C_{jl}/(\lambda_j-\lambda_l)$ for $j\ne l$ and $B_j=\sum_{l\ne j}\Omega_{jl}Z_l$. The simple-pole coefficients give $Z_j^TB_j+B_j^TZ_j=0$. Applying this identity to $\ker Z_j$ and using injectivity of $Z_j^T$ yields $B_j=H_jZ_j$. Multiplication by a right inverse of $Z_j$ gives $H_j^T=-H_j$. Take $\Omega_{jj}=-H_j$. This constructs a skew $\Omega$ with $\Omega Z=0$ and $[K,\Omega]=C$.

If $[K,\Omega]=0$ and $\Omega Z=0$, $\Omega$ annihilates every $K^jZ$; hence $\Omega=0$. The domain of these skew matrices is the skew space on $(\operatorname{im}Z)^\perp$, proving the dimension. The rational numerator after multiplication by $\prod_j(t+\lambda_j)^2$ has degree at most $2q-2$, proving the sample statement.\end{proof}
\begin{theorem}[Sharp null resolution]\label{thm:rate}
For fixed fully visible $K,Z,c$, there is a fixed finite matched-ray query set $Q_f$ such that both $Q_f$ and the entire nonnegative orthant $Q_{\rm all}$ satisfy, as $\eta\downarrow0$,
\begin{equation}\R_Q(\eta)=\begin{cases}\Theta(\eta),&m\le1,\\\Theta(\sqrt\eta),&m\ge2.\end{cases}\label{eq:rates}\end{equation}
Writing $C=C_\parallel+C_\perp$ for the Frobenius-orthogonal split along $\N\oplus\N^\perp$, the corresponding worst-case component radii have orders $\sqrt\eta$ and $\eta$, respectively, when those spaces are nonzero (a zero space has radius zero).
\end{theorem}
\begin{proof}Let $\lambda_0=\lambda_{\min}(K)>0$, $L_0=\|Z\|_\F^2/\lambda_0$. For $\delta\le c/2$, set $P=K+(u+cs)I$ and $U=sP^{-1/2}CP^{-1/2}$. Then $\|U\|_\op\le\delta/c\le1/2$ and resolvent expansion gives, uniformly over $s,u\ge0$,
\begin{align*}
G_C-G_0&=-sW(u+cs)^TCW(u+cs)+\mathcal E,\\
\|\mathcal E\|_\F&\le L\delta^2,\quad L=2L_0/c^2,\qquad
\|G_C-G_0\|_\F\le L_1\delta,\quad L_1=2L_0/c.
\end{align*}
Indeed the remainder is $Z^TP^{-1/2}U^2(I+U)^{-1}P^{-1/2}Z$. A unit direction in $\N$, scaled by $\sqrt{2\eta/L}$, gives a common transcript on the whole orthant for small $\eta$. A unit direction in $\N^\perp$, scaled by $2\eta/L_1$, gives the linear lower bound. Positive definiteness follows by the smallness of $\delta$.

Choose at least $2q-1$ distinct admissible bases and a common step $h$. These span $\mathbb R^n$ because $d\le q$. For null-compatible data, $\tr\Delta_i\le6\sqrt p\,\eta$ (the two dynamic matrices each differ from the null by at most $2\eta$). Proposition~\ref{prop:global} gives $\delta^2\le H\eta(1+a\delta)(1+2a\delta)$ for fixed $H>0$. Since $y^2/[(1+y)(1+2y)]$ is increasing for $y\ge0$ and equals $1/6$ at $y=1$, $6a^2H\eta<1$ implies $a\delta<1$ and then $\delta^2\le6H\eta$. This excludes remote alternatives, not merely local ones.

For the selected bases, the derivative map restricted to $\N^\perp$ has a positive least gain $\gamma$ with the maximum of the output Frobenius norms. From \eqref{eq:slope} and $F(T)\succeq0$,
\[
-a\delta\Delta\preceq hW^TCW-D_h\preceq a\delta\Delta.
\]
A symmetric matrix between these two bounds has Frobenius norm at most $a\delta\tr\Delta$: factor through $\Delta^{1/2}$ on its support and use the operator norm of the middle contraction. Also $\|D_h\|_\F=O(\eta)$ and $\tr\Delta=O(\eta)$ on the null-compatible set. Thus $\gamma\|C_\perp\|_\F=O(\eta)+O(\eta^{3/2})$. The component $\|C_\parallel\|_\F$ is at most $\delta=O(\sqrt\eta)$. When $m\le1$ the kernel vanishes, giving the linear total bound. The lower constructions and $\R_{Q_{\rm all}}\le\R_{Q_f}$ finish the proof.\end{proof}
The constants are model- and design-dependent. Weakly visible modes preclude a uniform vanishing radius over all full-visible static models. For instance, rotate $K=\operatorname{diag}(1,2)$ by a small nonzero angle while keeping $Z=e_1$, and compare $D=I$ with $D=K$ in the rotated model: the norm mismatch is one while the complete response difference is bounded by half the squared projection on the second eigenvector. The static data agree within each pair. No conclusion for noisy unknown static models follows from Theorem~\ref{thm:rate} alone.
\section{One dynamic slice: exact uniqueness versus noisy stability}
Let $Q_S$ be observations at $s=S>0$ and $2d$ distinct positive $u$ nodes, with exact fixed fully visible static model and its grade $d$. Let $Q_{S,\infty}$ be the complete positive slice. The following finite-slice reconstruction will be used both for exact agreement and for the derivative.

\paragraph{Finite-slice reconstruction.} Split the nodes into disjoint lists $U,V$ of length $d$ and write $A_s=K+sD$, $g_s(u)=G_C(s,u)$. At the null, shifting $K$ by $csI$ preserves the Krylov grade; by Lemma~\ref{lem:grade}, each of $X=[(A_s+u_iI)^{-1}Z]$ and $Y=[(A_s+v_jI)^{-1}Z]$ spans $n$ states. Form the cross arrays
\[
 L_{ij}=\frac{g_s(u_i)-g_s(v_j)}{v_j-u_i}=X_i^TY_j,\quad
 J_{ij}=\frac{v_jg_s(v_j)-u_ig_s(u_i)}{v_j-u_i}=X_i^TA_sY_j.
\]
Select an invertible $n$-minor $L_b$ at the null and keep its indices fixed. For any consistent alternative with this minor nonsingular, the same selected columns $X_b,Y_b$ are bases of the known $n$-dimensional state space. Let $G_U=X_b^TZ$ and $G_V=Z^TY_b$, obtainable from the selected rows of the vertical left responses and columns of the horizontal right responses. The matching uncentered minor $J_b$ satisfies
\begin{equation}\label{eq:reconstruction}
 G_C(s,u)=G_V(J_b+uL_b)^{-1}G_U,\qquad u\ge0.
\end{equation}
Indeed $J_b+uL_b=X_b^T(A_s+uI)Y_b$. This is the usual Loewner realization in the present sign convention \cite{mayo,zhang}, not a new realization principle. Exact agreement at the selected $2d$ nodes with the null thus implies agreement on the whole slice, including for $D\succeq0$. For each fixed off-node $u$, the reconstruction is smooth in the sampled data near the null since both relevant inverses are nonsingular there. If the first variations of all sampled responses vanish, the first variations of all four factors vanish, so the off-node derivative vanishes as well. The derivative is $-sW(u+cs)^TCW(u+cs)$, and rational continuation and Theorem~\ref{thm:kernel} identify its kernel with $\N$. The converse is immediate. In particular the fixed finite derivative has a positive least gain on $\N^\perp$.

 Define the closed orbit fiber
\begin{equation}\mathcal A_S=\left\{D=cI+\frac{O^TKO-K}{S}:O^TO=I,\ OZ=Z,\ D\succeq0\right\}.\label{eq:closedfiber}\end{equation}
\begin{theorem}[Closed-fiber limit and reflection threshold]\label{thm:slice}
Assume full visibility and known $n$. For either slice query set,
\begin{equation}\lim_{\eta\downarrow0}\R_Q(\eta)=\max_{D\in\mathcal A_S}\|D-cI\|_\F.\label{eq:limit}\end{equation}
For $m=0$ the radius is $\Theta(\eta)$. For $m=1$, write $K=\begin{psmallmatrix}A&b\\b^T&d_0\end{psmallmatrix}$ in an orthonormal basis adapted to $\operatorname{im}Z$. Then $b\ne0$, and
\begin{equation}
\begin{array}{c|c|c}
 &\text{Exact SPD null fiber}&\text{Small-noise resolution}\\\hline
 cS<2\|b\|_2&\text{unique}&\Theta(\eta)\\
 cS=2\|b\|_2&\text{unique}&\lim\R_Q=\sqrt2c\\
 cS>2\|b\|_2&\text{nonunique}&\lim\R_Q=2\sqrt2\|b\|_2/S
\end{array}\label{eq:threshold}
\end{equation}
For $m\ge2$ the exact SPD fiber is nonunique and the limiting radius is positive for every $S>0$.
\end{theorem}
\begin{proof}Set $A_0=K+cSI$, $A_1=K+SD$. For $D\succeq0$ both are positive definite. Equality at the $2d$ distinct nodes implies full equality by \eqref{eq:reconstruction}. Expansion at infinity gives equality of all matrix moments. The map $A_0^jZx\mapsto A_1^jZx$ extends by equality of all Krylov Gram products to an isometry, which is onto because the null spans $n$ states. It fixes $Z$ and intertwines the two symmetric matrices. Its transpose is an orthogonal $O$ as in \eqref{eq:closedfiber}. Conversely such conjugacy gives equal responses. This orbit mechanism is established symmetric realization theory \cite{hillar,sujuang}; the proof here covers real matrices and the closed constraint. The stabilizer is trivial, since commuting with $K$ and fixing $Z$ fixes every Krylov vector.

For the upper limit, use the null-selected $n$-minor $L_b$ from the finite-slice reconstruction and the matching uncentered minor $J_b$. For responses close enough to the null this minor stays nonsingular. The exact factorization $L_b=X_b^TY_b$, $J_b=X_b^TA_1Y_b$ implies $\tr(L_b^{-1}J_b)=\tr A_1$. The left side remains bounded as the responses approach the null. Since $D\succeq0$, $\tr D=(\tr A_1-\tr K)/S$ bounds $\|D\|_\F$. Hence every sequence of admissible alternatives with errors tending to zero has a convergent subsequence, with positive-semidefinite limit. The limit has the exact null response and belongs to the compact set $\mathcal A_S$. This proves the upper limit for $Q_S$, and therefore for the complete slice.

For the lower limit take any $D_*\in\mathcal A_S$ and $D_\epsilon=(1-\epsilon)D_*+\epsilon cI\succ0$ for $0<\epsilon\le1$. The resolvent identity bounds the response difference uniformly for $u\ge0$ by
\[
 S\epsilon\|Z\|_\F^2\|D_*-cI\|_\F/\lambda_0^2,
\]
while $\|D_\epsilon-cI\|_\F=(1-\epsilon)\|D_*-cI\|_\F$. Thus every positive error radius admits alternatives approaching the maximal closed-fiber mismatch. This proves \eqref{eq:limit}.

If $m=0$, $O=I$. If $m=1$, besides $I$ the only possible $O$ is the reflection across $\operatorname{im}Z$. Its mismatch has blocks $\begin{psmallmatrix}0&-2b/S\\-2b^T/S&0\end{psmallmatrix}$ and eigenvalues $\pm2\|b\|_2/S$ plus zeros. This gives the SPD and PSD thresholds, and its norm is $2\sqrt2\|b\|_2/S$. If $m\ge2$, small nontrivial rotations fixing $Z$ give SPD alternatives by continuity and the trivial stabilizer. In the two unique-closed-fiber regimes the radius tends to zero by \eqref{eq:limit}. The derivative on the selected $2d$ nodes is injective by the finite-slice kernel argument, since $m\le1$. The uniform quadratic remainder estimate from Theorem~\ref{thm:rate} then gives $\gamma\delta\le2\eta+L\delta^2$, with $\gamma>0$ for this fixed slice. Absorb $L\delta^2$ for small error to get a linear upper bound; the same theorem's linear lower example applies.\end{proof}
This theorem identifies a discontinuity between exact and noisy uniqueness at the reflection boundary. A lower bound $D\succeq d_{\min}I$ would alter the closed feasible fiber and must be stated separately. For codimension one the threshold can be expressed from exact static moments: choose independent columns $Z_b$ of $Z$, write $M_j=Z_b^TK^jZ_b$ and then
\begin{equation}\|b\|_2^2=\tr(M_0^{-1}M_2)-\tr((M_0^{-1}M_1)^2).\label{eq:b}\end{equation}
This follows by inserting the projector $Z_bM_0^{-1}Z_b^T$ and taking the trace of the squared cross block. It is not a finite-precision threshold certificate.

\paragraph{Fixed-design caveat.} The linear rate below the reflection threshold is not uniform as the slice approaches that threshold. For example, fix $K=\begin{psmallmatrix}3&1\\1&2\end{psmallmatrix}$, $Z=e_1$ and $c=1$. For $0<\epsilon<1$, choose $S=2(1-\epsilon)$ and $D_\epsilon=\begin{psmallmatrix}1&-1+\epsilon\\-1+\epsilon&1\end{psmallmatrix}\succ0$. Then $S<2\|b\|_2=2$ but $\|D_\epsilon-I\|_\F=\sqrt2(1-\epsilon)$. On this slice the alternative and null pencils have identical diagonal entries $a=3+S+u$, $d_0=2+S+u$; the alternative off-diagonal entry is $v=1-2(1-\epsilon)^2$, instead of $1$. Consequently
\[
 |G_{D_\epsilon-I}(S,u)-G_0(S,u)|=
 \frac{d_0|v^2-1|}{(ad_0-v^2)(ad_0-1)}\le 8\epsilon\qquad(u\ge0).
\]
Indeed $|v|\le1$, $1-v^2\le8\epsilon$ and $d_0/(ad_0-1)^2\le1$ since $a\ge3$, $d_0\ge2$. Thus the full-slice discrepancy tends to zero while the mismatch tends to $\sqrt2$. A practical design should allow a positive margin below the threshold; this example does not provide a noise-dependent margin certificate or a uniform rate for varying designs. This is consistent with Theorem~\ref{thm:slice}, whose constants concern a fixed slice.

\subsection{Two dynamic slices with exact static information}
\begin{corollary}[Sharp two-slice resolution]\label{cor:twoslice}
Under the hypotheses of Theorem~\ref{thm:rate}, take any $0<s_1<s_2$ and any $2d$ distinct positive $u$ nodes at each slice. With $Q$ the union of these finite query sets, both the total and componentwise radii have the same sharp orders as in Theorem~\ref{thm:rate}. The exact SPD null fiber is a singleton. In the class of protocols allowed to choose complete positive dynamic slices (or the sufficient finite sets just described), the minimal number of such slices for a vanishing bounded-error null radius is one if $m\le1$ and two if $m\ge2$. For $m=1$ a single slice must satisfy the strict inequality in \eqref{eq:threshold}. Static information is exact and supplied separately; no optimality of the number of individual $u$ samples is asserted.
\end{corollary}
\begin{proof}
At each null slice $s_j$, select an invertible cross Loewner minor $L_j^0$ of size $n$ and its shifted minor $J_j^0$, now shifted by subtracting $cs_j L_j^0$. Such minors exist because the null stiffness is $K+cs_j I$ and full visibility is unchanged by that shift. Use the same indices at an alternative, writing $L_j,J_j$. The true cross pencils factor as in the proof of Theorem~\ref{thm:slice}. In a sufficiently small data neighborhood of the null, $L_j$ is invertible, so the alternative is fully visible at that slice and $T_j=L_j^{-1}J_j$ is similar to $K+s_j C$. In particular, $b_j=\tr(T_j^2)$ equals $\tr((K+s_j C)^2)$, whereas $b_0=\tr(K^2)$ is known.

For completeness, the following explicit estimate specifies this data neighborhood without assuming $C$ is already small. For a minor entry from nodes $u,v$ the absolute error bounds, relative to the null, are $4\eta/|v-u|$ for $L$ and $2\eta(u+v+2cs_j)/|v-u|$ for the shifted $J$. Let $E_{L,j},E_{J,j}$ denote these nonnegative coefficient matrices (without the factor $\eta$). Set
\begin{align*}
 H_j&=(L_j^0)^{-1},\quad T_j^0=H_jJ_j^0,\quad t_j=\|T_j^0\|_\infty,\\
 r_j&=\||H_j|E_{L,j}\|_\infty,\quad e_j=\||H_j|E_{J,j}\|_\infty.
\end{align*}
Here absolute values are entrywise and $\|\cdot\|_\infty$ is the induced maximum row-sum norm. If $r_j\eta<1$, the Neumann bound gives $L_j$ invertible and
\[
 \|T_j-T_j^0\|_\infty\le d_j=\frac{\eta(e_j+r_j t_j)}{1-r_j\eta},\qquad
 |b_j-b_0|\le B_j=n(2t_j d_j+d_j^2).
\]
Indeed $(I+H_j(L_j-L_j^0))(T_j-T_j^0)=H_j(J_j-J_j^0)-H_j(L_j-L_j^0)T_j^0$; the trace bound follows by expanding the square and using $|\tr V|\le n\|V\|_\infty$.
Expansion of the second spectral moments, with no commutativity assumption, gives
\begin{equation}\label{eq:unequal}
 \delta^2=\frac{(b_2-b_0)/s_2-(b_1-b_0)/s_1}{s_2-s_1}
 \le\frac{B_2/s_2+B_1/s_1}{s_2-s_1}.
\end{equation}
These bounds concern every null-compatible SPD alternative, including a priori remote alternatives. They are explicit rational bounds for rational null data and nodes; failed gates give no certificate. Thus $\delta=O(\sqrt\eta)$. At either slice, the derivative in the expansion from Theorem~\ref{thm:rate} has kernel $\N$ by the finite-slice reconstruction argument. On $\N^\perp$ it has a positive least singular value for this fixed finite design. The uniform quadratic remainder, now applicable because $\delta\to0$, gives $\|C_\perp\|_\F=O(\eta)$. Also $\|C_\parallel\|_\F\le\delta$. The same all-orthant lower examples give matching orders on this subset. At zero error \eqref{eq:unequal} forces $C=0$. The single-slice cases and obstructions follow from Theorem~\ref{thm:slice}; zero dynamic slices give no information about $D$.
\end{proof}
The count is for a fixed design with exact static information, not arbitrary adaptive query strategies or joint estimation of unknown static parameters. The spectral identity is elementary; the connection to the sharp bounded-error exponents and the closed-fiber obstruction is the protocol-specific conclusion. The $2d$ count is sufficient, not proved minimal. Fewer than $d$ nodes at one slice cannot uniformly certify exact proportionality: take a nonzero vector orthogonal to the sampled null probe span and add a positive rank-one perturbation to $D=cI$. The sampled responses are unchanged. This lower bound for one slice does not settle the minimum individual-node count or general adaptive designs.
\section{Static Gram certificates from measured responses}
The standard divided-difference matrices \cite{mayo,anderson,antoulas2,zhang} are
\[
 L_{ij}=\frac{g(u_i)-g(v_j)}{v_j-u_i}=W(u_i)^TW(v_j),\quad
 J_{ij}=\frac{v_jg(v_j)-u_ig(u_i)}{v_j-u_i}=W(u_i)^TKW(v_j).
\]
For equally sized lists $U,V$ of pairwise distinct positive nodes, put $q(x)=\prod_i(x+u_i)/\prod_j(x+v_j)$ and
\[
 H_{ji}^{(0)}=\frac{\prod_{l\ne i}(u_l-v_j)}{\prod_{l\ne j}(v_l-v_j)},\quad H=H^{(0)}\otimes I_p.
\]
With $X=[W(u_i)]$, $Y=[W(v_j)]$, partial fractions give $YH=q(K)X$ (multiply by $\prod_j(x+v_j)$ and evaluate at $-v_j$). Hence $LH=X^Tq(K)X$ and $JH=X^TKq(K)X$. The transform is not claimed novel. A noisy rank lower bound follows by certifying a principal Gram minor positive definite. An independent cap is required to turn a lower bound into exact visibility. A numerical rank plateau is not an upper-rank certificate. In exact data the rectangular Loewner rank is $\dim E_{\min(|U|,|V|)}$: in polynomial Krylov coordinates its pairing is the positive metric $[P_U(K)P_V(K)]^{-1}$ between nested Krylov spaces. This gives an absorbing exact grade plateau, not a noisy plateau rule.

For symmetric entrywise radii $E_G,E_J$ around symmetric Gram centers $\widehat G,\widehat J$, the row-sum diagonal envelopes bound all perturbations in Loewner order, by $2|x_ix_j|\le x_i^2+x_j^2$. If selected $G_-\succ0$ and the ambient cap equals the minor size, let $q_+=\prod_i\max(1,u_i/v_i)$. Then $X_b^TX_b\succeq G_-/q_+$, so the selected columns span and the frame lower bound $[q_+\tr(G_-^{-1})]^{-1}$ is valid. A certified inequality $bG_- -J_+\succ0$ gives $K\prec bI$ by congruence on the selected basis. Similarly $J_- -\ell G_+\succ0$ gives a positive lower bound. For variable ray steps, scale selected columns by verified positive factors $d_i\le h_i/\sqrt{b+t_i}$ and use the corresponding congruence of $G_-$ to get $\alpha_w$ in Proposition~\ref{prop:global}. Failure of any required rank, inverse, or relative-bound gate returns HOLD. These are exact rational sufficient calculations, not a claim of general floating-point backward stability or of optimal measurement design.
\section{Three-slice norm certification with shared measurement errors}
At each slice $s$, apply the previous Gram identity to $K_s=K+sD$. If a selected minor of size $n$ has been certified positive definite, the selected Gram pencil represents $K_s$ by similarity. With shift $\xi=cs$ its moments are $a_s=\tr(K+sC)$ and $b_s=\tr((K+sC)^2)$. Thus
\begin{equation}\tr C=(a_S-a_0)/S,\qquad \|C\|_\F^2=(b_{2S}-2b_S+b_0)/(2S^2).\label{eq:trace}
\end{equation}
No commutativity assumption is needed. This elementary identity determines the norm, not the matrix. Unlike Corollary~\ref{cor:twoslice}, this procedure is for a general alternative with separately measured static response, not just a null-compatible response for exact known $K,Z$. Every used slice must pass its own full-visibility gate; exact static information can replace the zero-slice measurements if available. For exact data and full visibility at zero, a selected Krylov determinant polynomial in $s$ is nonzero at zero and has degree at most $n(n-1)$. At most $2n(n-1)$ positive values of $S$ are excluded by the pair $S,2S$ for this determinant. Exact finite search can therefore find a fully visible triple. Finite-error rank failure remains possible and is not evidence of zero mismatch.
\begin{proposition}[Correlated moment enclosures]\label{prop:corr}
Write the selected Gram and shifted stiffness centers as $g,d$, $g\succ0$. Suppose shared measurement coordinates $z_l\in[-r_l,r_l]$ yield true selected matrices $g+E,d+F$, where
\[
 E=\sum_l C_lz_l,\qquad F=-\sum_l v_l C_lz_l,\qquad v_l=x_l+cs,
\]
with symmetric $C_l$ and corresponding node $x_l$. This relation follows from the divided differences: a perturbation of the response at $x_l$ changes $J$ by $-x_l$ times its change in $L$, and the shift adds $-cs$. Suppose verified bounds $\|g^{-1/2}Eg^{-1/2}\|_\op\le\rho<1$, $\|g^{-1/2}Fg^{-1/2}\|_\op\le\varepsilon$ are known. Let $A=g^{-1/2}dg^{-1/2}$, $t=\|A\|_\F$, $T=g^{-1}d$ and
\begin{align*}
 l_1&=\sum_l r_l|\tr((v_lg^{-1}+Tg^{-1})C_l)|,\\
 l_2&=2\sum_l r_l|\tr((v_lTg^{-1}+T^2g^{-1})C_l)|,\\
 L_*=\sqrt n\varepsilon+\rho t,&\qquad R_*=\rho L_* /(1-\rho).
\end{align*}
Then the true shifted pencil moments lie in the center intervals with radii
\begin{equation}e_1=l_1+\sqrt n R_*,\qquad e_2=l_2+2tR_*+(L_* /(1-\rho))^2.\label{eq:radii}\end{equation}
\end{proposition}
\begin{proof}Let $e,f$ be the two whitened errors. The true pencil is similar to $B=(I+e)^{-1}(A+f)=A+L+R$, with $L=f-eA$, $R=-(I+e)^{-1}eL$. Thus $\|L\|_\F\le L_*$, $\|R\|_\F\le R_*$ and $\|B-A\|_\F\le L_* /(1-\rho)$. The linear trace terms $\tr L$ and $2\tr(AL)$ are linear in the shared source coordinates, and their exact coefficient sums are $l_1,l_2$ by cyclicity of trace. Expanding $\tr B^2$ and applying $|\tr XY|\le\|X\|_\F\|Y\|_\F$ gives the radii. The argument permits indefinite shifted spectra and repeated eigenvalues.\end{proof}
The whitening is only for the proof. For example, a rational invertible congruence $P$ with $P^TgP\succeq\lambda I$ certified by a positive Gershgorin bound gives $\rho\le\|\sum_l r_l |P^TC_lP|\|_\infty/\lambda$ (entrywise absolute values), and similarly for $\varepsilon$ using $|v_l|$. The exact arithmetic uses trace expressions and rational upper square-root enclosures. This treats shared response errors before taking absolute values; generic structured Loewner sensitivity is established, including shared data perturbations \cite[Eq.~(4.55), Sec.~4.2]{zhang}. The specific nonasymptotic trace radii and property certificate are the contribution candidates, not the idea of structured perturbations. Interval propagation in \eqref{eq:trace} gives a norm interval, intersected with nonnegativity and the trace-derived lower bound. At fixed fully visible slices the analytic squared-norm error radius is $O(\eta)$; the norm interval has $O(\sqrt\eta)$ width near zero and $O(\eta)$ at fixed nonzero norm, when arithmetic enclosures are refined accordingly. A fixed dyadic square-root grid introduces its own resolution floor.
\section{Synthetic evidence and limitations}
The S08--S13 companion fixtures are rational synthetic pencils, not physical observations. The principal numerical comparisons below are saved synthetic results with source hashes checked in S14. In S19 the SHA-pinned S13 full local replay completed: 290 named checks and 92 independent orbit checks reproduced their saved certificates byte-for-byte. This resolves the earlier S13 replay gap, not a replay of all ancestor producers. A grid of $b$ absolute fractional bits means response entries rounded with error at most $2^{-b-1}$, not IEEE binary64 relative precision.
\begin{center}\small
\begin{tabular}{lrrr}\toprule
Model (full visibility)&$n$&$k$&$\dim\N$\\\midrule
near&2&2&0\\receiver&15&4&55\\witness&10&4&15\\\bottomrule\end{tabular}
\end{center}
\begin{center}\small
\begin{tabular}{llp{6.1cm}}\toprule
Case&grid bits&Certified norm interval (display rounded)\\\midrule
witness mixed, old nodes, S12&53&$[0.003115,0.273800]$\\
witness mixed, same nodes, S13&53&$[0.027900,0.028568]$\\
witness mixed, new nodes, S13&53&$[0.0282137,0.0283651]$\\
receiver diagonal, new nodes, S13&80&$[0.0213132,0.0389944]$\\
receiver diagonal, new nodes, S13&53&$[0,272.351]$ (not practically useful)\\\bottomrule\end{tabular}
\end{center}
For the earlier $2n$-node version of Corollary~\ref{cor:twoslice}, the S16 companion implements the explicit null-centered two-slice bound in exact rational arithmetic. Across 36 synthetic model/direction/scale cases, 27 pass both inverse gates and enclose the true squared norm, and nine return HOLD. S17 independently tests the $2d$-node refinement on seven synthetic models (14 slices): 180 exact checks, including off-node reconstruction and first-variation rank checks. For receiver ($d=4$) and witness ($d=3$), sufficient two-slice totals decrease from 60 to 16 and 40 to 12. The derivative ranks are 65 and 40, respectively (modular lower bounds matched by the analytic upper bound). Four of 14 slice gates pass, and only one model passes both; the two large models return HOLD. S19 adds 452 independent rational checks of Theorem~\ref{thm:slice} and Corollary~\ref{cor:twoslice}; 6 of 18 synthetic cases pass both slice gates, and 12 return HOLD. The reduced sufficient sample count does not imply a sharper finite-error bound. Additional finite error-box, reflection, and gate-boundary checks are included; these are finite regression checks, not a general theorem proof. The same-data witness improvement concerns an interval width, not a universal speedup. New nodes were selected exploratorily. The 15-state model still lacks a useful 53-bit anisotropic norm certificate. Large-scale binary64 directed arithmetic and fully noisy-static componentwise certification are open. Near-null componentwise calculations for large models in S11 used exact static matrices for derivative rows. A small binary64 pilot exists in S12 only. No optimality of node design or all-protocol sample complexity is claimed.

If the same positive forms are independently given in a lattice wave equation $Bq_{tt}=M\mathcal D_\ell q-Aq$ with a common time coordinate and common spatial stencil, full proportionality $D=cI$ gives common principal squared speed $1/c$. A certified $\delta<c$ gives the squared speed interval $[1/(c+\delta),1/(c-\delta)]$. This is a conditional continuum principal-symbol statement, not finite-lattice Lorentz invariance, a derivation of gravity or a microscopic result.
\section{Relation to prior work and limitations}
Inverse convexity, rational Krylov spans, Loewner realization, positive-pencil perturbation, and orthogonal equivalence of minimal symmetric realizations are established \cite{nordstrom,mayo,anderson,antoulas2,zhang,hillar}. In particular, Schulze et al. \cite[Thms.~3.1--3.2]{schulze} describe standard Loewner realization and structured tangential interpolation. For the affine single-slice structure, their standard signs give $\mathbb L=-L_b$, $\mathbb L_\sigma=J_b$ with uncentered $J_b$; hence the reconstruction used in Theorem~\ref{thm:slice} is an instance of the known realization formula. Its role here is to preserve the first-variation kernel on a grade-dependent finite design and to control remote alternatives with a common known dimension; the reconstruction itself is not a novelty claim. General local and global parametric identifiability is classical \cite{glover}. Optimal recovery relates worst-case resolution to a modulus of continuity \cite[Sec.~10]{donoho}; we specialize that principle to a fixed-null nonlinear resolvent map on a positive-definite feasible set, rather than asserting a new general recovery theory. More specifically, Su and Juang \cite[Eqs.~(14)--(17)]{sujuang} analyze the orthogonal transformation freedom in symmetric physical-coordinate identification with limited sensors and actuators. Their constrained transformation problem specializes to $Q=R=Z^T$ and $P^TP=I$, i.e., $P$ acts as the identity on $\operatorname{im}Z$ with an arbitrary orthogonal complementary block. Together with symmetric realization equivalence this accounts for the underlying orbit and its tangent freedom; neither mechanism is claimed new. The extra restriction here is that the affine inertia $cI+(O^TKO-K)/S$ be positive definite, or in the vanishing-error limit positive semidefinite. The fixed-null, bounded-error radius and the associated slice-count statement ask a more specific question than unique physical-coordinate recovery. Grabovsky \cite[Thm.~2.4, Thm.~2.6]{grabovsky} treats scalar Stieltjes interpolation feasibility, uniqueness at an interpolation-body boundary and least-squares reconstruction. Those results are directly relevant to static response uncertainty but concern a different information object than the fixed calibrated mismatch radius. In particular we do not claim to introduce noisy Stieltjes reconstruction. The strongest candidate contributions are the fixed-model exponent and component classification (Theorem~\ref{thm:rate}), the SPD versus PSD slice-fiber limit (Theorem~\ref{thm:slice}), the dynamic-slice count and grade-dependent finite attainment of these exponents (Corollary~\ref{cor:twoslice}), and their coupling to checked property-specific certificates (Proposition~\ref{prop:corr}). The present literature comparison is not an exhaustive priority search. The original Mayo--Antoulas, two-variable interpolation and Glover--Willems journal proofs still require complete theorem-level comparison. Su--Juang was checked from the NASA text extraction and official record; page-image verification of its scanned formulas was unavailable during this revision. The limited comparison does not establish priority; novelty remains unconfirmed.

The historical v0.2.0 response-realization benchmark (minimal states 4 for its response-only approximation, 10 for the specified moment approximation, 15 for exact realization) and partial-visibility compression theory are retained as companion evidence, not asserted as new here. This manuscript focuses on full-visibility calibrated certification. It is primarily AI-generated research; no external human expert peer review or formal proof verification has been performed. The new boundary proof is supported by independent finite rational witnesses, which do not constitute proof of general statements. The S14--S20 reports, retained in the companion research archive, record source lineage, replay scope, independent checks, and open gates. The companion archive has not yet been publicly released. S15, S17 and S19 are internal AI adversarial reviews. S19 supports the revised Theorem~\ref{thm:slice} and Corollary~\ref{cor:twoslice} within their stated contracts; S20 incorporates its limited review, not an external referee decision. The mathematical claims and principal proof statements are otherwise unchanged from S18. The author has reviewed the stated claims, limitations and cited literature, understands portions of the proofs, considers the work reasonably correct and meaningful, and accepts responsibility for the manuscript. No funding or conflicts of interest are declared. The author has approved this version for preparation; actual submission and external release remain subject to separate authorization.

\end{document}